\ifdefined\pdftrailerid\pdftrailerid{}\fi

\documentclass[11pt]{article}
\usepackage[letterpaper,left=.95in,right=.95in,top=.88in,bottom=.89in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage{graphicx,placeins}
\usepackage[font=small,labelfont=bf,labelsep=period,margin=0pt]{caption}
\usepackage[hidelinks]{hyperref}
\newcommand{\thetitle}{How many carriers suffice for exact heralded recovery under special unitary covariance?}
\hypersetup{pdftitle={How many carriers suffice for exact heralded recovery under special unitary covariance?},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\pf}{p_{\mathrm{opt}}}
\newcommand{\ps}{p_{\mathrm{sing}}}
\newcommand{\W}{\mathcal W}
\newcommand{\Bc}{\mathcal B}

\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[1]
\title{\thetitle}
\author{Mark Gladden - Astra 6.2\\[-1pt]{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\begin{center}
{\LARGE\linespread{1.05}\selectfont How many carriers suffice for exact heralded recovery\\under special unitary covariance?\par}
\vspace{7pt}
{\large Mark Gladden - Astra 6.2\par}
{\small EQP.ai research laboratory\par}
\end{center}
\begin{abstract}
How many fundamental carriers are needed to recover one fundamental qudit with nonzero probability after any two known erasures? We require an exactly SU($d$)-equivariant isometric encoder and a successful decoding branch whose composition with encoding and erasure is an input-independent multiple of the identity channel. The minimum length is $2d+1$. At the preceding admissible length $d+1$, the optimal worst-site probability for one erasure is $d/(d+1)$, yet every encoder has a pair whose erasure makes exact recovery impossible even with postselection. We compute the optimal probability for each encoder and erased set at this length. For a Haar-random multiplicity vector at general admissible lengths, an intersection of projected kernels gives the dimension of the available recovery support. At length $2d+1$, one Haar draw almost surely admits a survivor decoder for every $d$-site erasure. Restricting its certificate to the erased determinant singlet gives an exact beta law at a fixed location and a simultaneous lower bound, without assuming independent locations.
\end{abstract}

\section{The finite-length question}
Four qutrits can carry one qutrit so that, whichever carrier is lost, decoding recovers the input exactly with probability $3/4$. No equivariant encoding into four qutrits has a positive chance of exact recovery for \emph{every} pair of losses. Seven qutrits suffice for that task. They can in fact give positive exact success for every triple of losses. The center of the symmetry group excludes lengths five and six. Ruling out four requires a separate obstruction. What fails at four is not a bound on the mean fidelity. The exterior-survivor block of the reshaped encoder has just one row. If the two erased coefficients differ, that row rules out every nonzero exact recovery filter.

Figure~\ref{fig:locations} shows the distinction between an individual location and the worst location for two four-qutrit encoders. The exact values follow from Theorem~\ref{th:first} and Corollary~\ref{co:zero}.

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{figures/hook-locations.pdf}
\caption{\textbf{Where a four-qutrit encoder succeeds.} Each entry is the optimal exact success probability for that encoder and that known erased set (sites numbered 1--4). The cyclic encoder has coefficients $(1,\mathrm i,-1,-\mathrm i)/2$ in \eqref{eq:c}; the routing encoder puts the input at site~4 and a determinant tensor on the other three. Routing recovers perfectly after some pairs, yet neither code survives its worst pair with positive probability.}\label{fig:locations}
\end{figure}

Let $d\ge2$, $H=\C^d$, and give the logical space $L=H$ and each physical carrier the fundamental representation of $\SU(d)$. An encoder is an isometry $V:L\to H^{\otimes n}$ with $Vg=g^{\otimes n}V$ for all $g\in\SU(d)$. We allow neither an auxiliary representation at encoding nor an accessible classical label specifying an encoding branch. A known set $B$ of $t$ carriers is erased. Its complement $S$ has size $s=n-t$. We maximize $p$ over completely positive trace-nonincreasing maps on the survivors satisfying
\begin{equation}\label{eq:op}
 \mathcal R_B\big(\tr_B(V\rho V^\dagger)\big)=p\rho
\end{equation}
for all inputs. This is equality of linear maps, hence also equality in the presence of an untouched reference. Write $\pf(V,B)$ for the maximum and $p^*(n,t)=\sup_V\min_{|B|=t}\pf(V,B)$. Both the encoder and the location are known to the decoder. The erasure flag reports the missing sites. A second flag reports whether the operation in \eqref{eq:op} succeeded. Failure need not preserve the input. Any smaller erased set can be enlarged by discarding extra carriers.

\par\bigskip
\begingroup\interlinepenalty=10000\predisplaypenalty=10000\postdisplaypenalty=10000
\begin{theorem}[The first two nontrivial lengths]\label{th:main}
Among $n\ge2$, an equivariant encoder with positive exact success for every pair of erasures exists precisely at lengths $n=dm+1$ with $m\ge2$. At $n=d+1$ one has
\[
 p^*(d+1,1)=\frac{d}{d+1},\qquad p^*(d+1,t)=0\quad(2\le t\le d+1).
\]
At $n=2d+1$ a Haar-random encoder in the fundamental multiplicity space has positive success for every $d$-site erasure, almost surely. Put
\[
 K=\frac{d(2d+1)}{(d+2)(d+1)}\binom{2d}{d},
 \qquad N_B=\binom{2d+1}{d}.
\]
With probability at least one half, the same encoder admits a successful recovery at all $N_B$ locations with probability at least $1/[2N_B(K-1)]$ at each.
\end{theorem}
\endgroup

The allowed lengths follow from $g=\exp(2\pi i/d)I$: equivariance forces $n\equiv1\pmod d$. The issue is therefore whether the first admissible length beyond one works, and what the next length can do if it does not. Section~\ref{sec:gram} identifies which erased-system directions support a successful operation. Section~\ref{sec:block} computes that space for a generic encoder. A generic zero alone would leave open special encoders. In Section~\ref{sec:hook} we solve for \emph{all} encoders at $d+1$. Section~\ref{sec:threshold} proves sufficiency at $2d+1$ and computes the law of one explicit filter. Section~\ref{sec:twirl} explains why a permutation-averaged converse can be nearly one when the optimized worst-pair probability is zero.

\paragraph{Relation to earlier work.}
Wu and Chen~\cite[Sec.~4, Prop.~9]{wu} characterize unambiguous correction by one-sided recovery of a maximally entangled state. Kukulski, Pawela and Pucha\l a~\cite{kpp} give probabilistic Knill--Laflamme conditions and dimension bounds for random noise channels (Theorems~1 and~16 of the preprint). These results supply the operational starting point. Lemma~\ref{lm:gram} uses Douglas's contraction factorization~\cite[Thm.~1]{douglas}. Equation~\eqref{eq:sdp} is Hirche's positive quantum Doeblin SDP for the erased complementary channel~\cite[Prop.~III.3, Cor.~III.4]{hirche}, up to Choi normalization, factor order and full transpose; his Eq.~(III.31) treats depolarization. Here the noise comes from a specified partial trace of one fixed equivariant isometry. The different irreducible components share an erased-system filter. Bartlett \emph{et al.}~\cite{brst} previously studied exact conditional decoding by sectors for quantum reference frames. We do not assume an available token. Alhejji \emph{et al.}~\cite{alhejji} study simultaneous recovery probabilities after erasure without imposing this representation class. For $d\ge4$ the bad pair in Theorem~\ref{th:main} is strictly smaller than half of the physical system.

The symmetry of the encoder itself is familiar from approximate covariant coding~\cite{kong}. In particular, Theorem~9 of Elovenkova, Hu and Yelin~\cite{ehy} uses the same Haar multiplicity ensemble to bound the purified-distance error of a recovery channel at fixed $d,t$ and sufficiently large $n$. Their determinant-block seed includes two singlets at $n=2d+1$ (Eq.~(C37)). Lemma~C.39 bounds the background marginals; Proposition~C.40 gives the permutation-mean complementary channel and Theorem~8 proves simultaneous diamond-norm concentration around it. Small unconditional error is a different conclusion from the existence of an exact accepted channel at a given finite length. Averaging Gram matrices can remove the kernel obstruction for individual encoders. It cannot be inferred by substituting a fidelity estimate into a success probability.

For each odd $n\ge5$, IRSI~\cite{irsi} exhibits a pure covariant qubit encoder with reference--erased-pair marginal $[(n+3)I_8-2(S_{12}+S_{13}+S_{23})]/(8n)$ at every pair (singlet convention; $S_{ij}$ is a swap). The full-rank marginal is a benchmark for Lemma~\ref{lm:gram}; the note optimizes entanglement fidelity under trace-preserving recovery, not heralded success. Our seven-qubit diagonal control retains only the nonconstant strings of Steane's logical codewords~\cite[Sec.~3(c)]{steane}.

\section{A support criterion for a fixed encoder}\label{sec:gram}
Put $E=\overline{H_B}$, the complex conjugate of the erased space. In an orthonormal basis of $H_B$ write $A_e=(\langle e|_B\otimes I_S)V$ and define
\begin{equation}\label{eq:gram}
 M_B:L\otimes E\longrightarrow H_S,\quad M_B(a\otimes\bar e)=A_ea,
 \qquad G_B=M_B^\dagger M_B .
\end{equation}
The conjugate in the domain makes this map complex-linear. Under the group action $M_B$ intertwines $g\otimes\bar g^{\otimes t}$ with $g^{\otimes s}$.

\begin{lemma}[Fixed-encoder probabilistic correction]\label{lm:gram}
For every $V$ and $B$,
\begin{equation}\label{eq:sdp}
 \pf(V,B)=\max\{\tr T:T\succeq0,\ I_L\otimes T\preceq G_B\}.
\end{equation}
Define $\W(G)=\{w\in E:L\otimes w\subseteq\ran G\}$. This is the largest possible support of a feasible $T$, and
\begin{equation}\label{eq:partial}
 \W(G)=\ker\big(\tr_L P_{\ker G}\big).
\end{equation}
\end{lemma}
\begin{proof}
Let $R_j$ be successful Kraus operators. For $p>0$ the Choi operator of $p\,\id$ has rank one. Its decomposition into the vectorized products $R_jA_e$ therefore gives $R_jA_e=c_{je}I_L$ for every $j,e$. The same statement with all $c_{je}=0$ holds for $p=0$. Stack the $R_j$ into the contraction $A:b\mapsto\sum_jR_j b\otimes|j\rangle$. Then $AM_B=I_L\otimes C$, where $C=(c_{je})$, so $T=C^\dagger C$ is feasible and $\tr T=p$. Conversely, given a feasible $T$, define $A$ on $\ran M_B$ by $A(M_Bx)=(I_L\otimes\sqrt T)x$. The inequality in \eqref{eq:sdp} implies $\|A(M_Bx)\|\le\|M_Bx\|$, so this is well-defined even at deficient rank. Extend by zero to the orthogonal complement and use the components of $A$ as Kraus operators. Feasible $T$ form a compact set because $d\tr T\le\tr G_B=d$.

Positivity and order imply $\ker G\subseteq\ker(I_L\otimes T)$, or $L\otimes\supp T\subseteq\ran G$. Conversely, if $G\ne0$, then $G\succeq\lambda_{\min}^+(G)P_{\ran G}\succeq\lambda_{\min}^+(G)(I_L\otimes P_{\W(G)})$. If $G=0$ only $T=0$ is feasible. For an orthonormal basis $(a_j)$ of $L$, the quadratic form of $\tr_L P_{\ker G}$ on $w$ is $\sum_j\|P_{\ker G}(a_j\otimes w)\|^2$. Its kernel gives \eqref{eq:partial}.
\end{proof}

\section{Multiplicity blocks and their common support}\label{sec:block}
Write $n=dm+1$ with $m\ge1$. For a partition $\lambda$, padded to $d$ rows, $U_\lambda$ denotes the irreducible unitary-group module restricted to $\SU(d)$, $D_\lambda=\dim U_\lambda$, and $F_\lambda$ the Specht space of dimension $f^\lambda$. Schur--Weyl duality gives
\begin{equation}\label{eq:sw}
 H^{\otimes b}=\bigoplus_{\lambda\vdash b,\,\ell(\lambda)\le d}U_\lambda\otimes F_\lambda .
\end{equation}
For weakly decreasing integer $d$-tuples, shifting all entries by one tensors with the determinant. It has no effect on the special unitary representation. In a tensor power of \emph{fixed} degree the total number of boxes selects a unique shift. The fundamental appears at degree $n$ with $\Lambda=(m+1,m,\dots,m)$, hence multiplicity $K=f^\Lambda$. By Schur's lemma an equivariant isometry picks exactly one unit vector in $F_\Lambda$. The Haar distribution below is the uniform complex unit vector in this space. The Schur--Weyl decomposition, the hook formula and the one-box Pieri rule are used in their usual forms~\cite{fulton}.

Given $\mu\vdash t$, form the reversed complement $a(\mu)=(m-\mu_d,\dots,m-\mu_1)$. The magnetic irreps in $L\otimes\overline{U_\mu}$ are labeled by
\begin{equation}\label{eq:pieri}
 \Bc(\mu)=\{a(\mu)+e_j:\ j=1\ \text{or}\ a(\mu)_{j-1}>a(\mu)_j\}.
\end{equation}
Indeed the dual highest weight is the reversed negative tuple, and adding $m$ to every component then adding one box gives degree $s$. Pieri's rule, applied after a determinant shift when necessary, gives each term once. A label with negative last entry is a magnetic irrep in the \emph{domain} of $M_B$ but has no copies in the physical survivor tensor power. It must be kept as a zero-row constraint. With $f^\nu=0$ in this case put
\[
 r_\nu=f^\nu,\qquad k_\nu=\sum_{\mu:\nu\in\Bc(\mu)}f^\mu,
 \qquad q_\nu=(k_\nu-r_\nu)_+ .
\]

\begin{lemma}[Block form]\label{lm:block}
For one fixed $B$ there are orthonormal multiplicity coordinates $z$ in which a nonzero vector specifies an encoder after division by $\|z\|$. Its Gram blocks are
\begin{equation}\label{eq:block}
 G_{B,\nu}=\frac{d}{D_\nu\|z\|^2}I_{D_\nu}\otimes X_\nu^\dagger X_\nu,\qquad
 X_\nu\in\C^{r_\nu\times k_\nu}.
\end{equation}
The entries of all $X_\nu$ together are the coordinates of $z$. Their columns for different incident $\mu$ occur in the \emph{same} matrix.
\end{lemma}
\begin{proof}
Use the inner product $\tr(V^\dagger V')/d$ on intertwiners. Reshaping $V$ to $M_B$ preserves its unscaled Hilbert--Schmidt norm. In the decomposition \eqref{eq:pieri} of the domain, the $\nu$ multiplicity space is the direct sum of $\overline F_\mu$ over the incident $\mu$. In the range it is $F_\nu$. All equivariant matrices between these spaces take the form $\bigoplus_\nu I_{D_\nu}\otimes Y_\nu$, with \emph{arbitrary} $r_\nu$-by-$k_\nu$ matrices $Y_\nu$. This is a bijection because reshaping is invertible and carries the two intertwiner conditions into one another. In the scaled inner product the squared norm is $\sum_\nu (D_\nu/d)\|Y_\nu\|_{\rm HS}^2$. Rescaling to orthonormal coordinates thus gives $Y_\nu=\sqrt{d/D_\nu}\,X_\nu/\|z\|$. In particular $\sum_\nu r_\nu k_\nu=K$. A normalized complex Gaussian vector gives Haar measure and, before division by $\|z\|$, independent standard complex entries in these coupled coordinates.
\end{proof}

\begin{theorem}[Generic support]\label{th:generic}
For a Haar multiplicity encoder, almost surely at every erased set of size $t$,
\begin{equation}\label{eq:dim}
 \W(G_B)=\bigoplus_{\mu\vdash t,\,\ell(\mu)\le d}\overline U_\mu\otimes W_{\mu,B},
 \qquad
 \dim W_{\mu,B}=\left[f^\mu-\sum_{\nu\in\Bc(\mu)}q_\nu\right]_+ .
\end{equation}
This is a dimension of support, not a lower bound on the nonzero eigenvalues of a filter.
\end{theorem}
\begin{proof}
The definition of $\W$ and equivariance imply that $\W$ is invariant in $E$. The projection onto it commutes with the group. Since the erased shapes have the same size, distinct shapes are inequivalent as $\SU(d)$-modules, which gives the displayed form. A candidate invariant subspace with multiplicities $W_\mu$ fits $L\otimes\W\subseteq\ran G_B$ precisely when, for every $\nu$, the direct sum of its incident $W_\mu$ is orthogonal to $\ker X_\nu$ in the $k_\nu$-column space. Equivalently, $W_\mu$ must be orthogonal to each projection of $\ker X_\nu$ onto the $f^\mu$-coordinate block. All these orthogonality constraints are necessary even if no filter is put on the other erased shapes.

Almost surely a Gaussian $X_\nu$ has rank $\min(k_\nu,r_\nu)$, by absolute continuity and a nonzero maximal minor. Its kernel is a uniformly oriented $q_\nu$-plane. A Gaussian matrix with $q_\nu$ columns spans a subspace of this same law, and its restriction to $f^\mu$ rows has rank $\min(f^\mu,q_\nu)$ almost surely. This includes the empty and full kernels. For a fixed $\mu$ the projections from distinct $\nu$ are independent and unitarily invariant in the same $f^\mu$-space. They therefore span $\min(f^\mu,\sum_{\nu\in\Bc(\mu)}q_\nu)$ dimensions: one may concatenate independent Gaussian spanning matrices for the projected subspaces and take their rank. Taking the orthogonal complement proves \eqref{eq:dim}. There are finitely many locations. The intersection of their probability-one events still has probability one.
\end{proof}

For example, at $(d,n,t)=(3,7,3)$ the erased shapes $(3,0,0),(2,1,0),(1,1,1)$ have allowed multiplicities $0,1,1$. For the middle shape the neighbors are $(3,1,0),(2,2,0),(2,1,1)$, with $(r_\nu,k_\nu)=(3,2),(2,3),(3,3)$ respectively. Only the second block projects a kernel constraint, leaving one of the two multiplicity directions. The total support dimension is $8\cdot1+1\cdot1=9$ inside an erased space of dimension $27$.

Figure~\ref{fig:blocks} traces the constraints through all three erased shapes in this example.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/support-graph.pdf}
\caption{\textbf{Nine support dimensions out of 27.} For three erased qutrits at $n=7$, each edge is a branch of \eqref{eq:pieri}. Its right endpoint has $r_\nu$ rows and $k_\nu$ columns. A positive deficit removes multiplicity directions from every incident erased shape, up to the available dimension. The dashed edge ends at a zero-row block outside the physical survivor space. The three magnetic dimensions are $10,8,1$, so the surviving multiplicities $0,1,1$ give $10\cdot0+8\cdot1+1\cdot1=9$ for a Haar encoder almost surely. This is a dimension, not a success rate.}\label{fig:blocks}
\end{figure}

\FloatBarrier
\section{Every encoder at the first nontrivial length}\label{sec:hook}
Put $n=d+1$. Let $\varepsilon$ be the normalized determinant tensor in $H^{\otimes d}$. For $1\le i\le n$ set
\[
 J_i a=(-1)^{i-1}a_i\otimes\varepsilon_{[n]\setminus\{i\}},
\]
where the carriers of $\varepsilon$ are in increasing order and the factors are returned to their physical positions. These are equivariant isometries. The sum of the $J_i$ vanishes: on each $a$, it is proportional to the antisymmetrization of $a\otimes\varepsilon$, and $\bigwedge^{d+1}H=0$. A site permutation $\pi$ sends $J_i$ to $\operatorname{sgn}(\pi)J_{\pi(i)}$. The pair products $J_i^\dagger J_j$ are scalar by equivariance and have one common value for $i\ne j$. Left multiplication of the vanishing sum by $J_i^\dagger$ shows that value is $-I/d$. Thus the Gram matrix in the scaled intertwiner inner product is $(n/d)(I-\boldsymbol1\boldsymbol1^\dagger/n)$. Its rank $d$ is the entire multiplicity $f^{(2,1^{d-1})}=d$. Every encoder has the form
\begin{equation}\label{eq:c}
 V(c)=\sqrt{d/n}\sum_i c_iJ_i,\qquad
 \sum_i c_i=0,\qquad \sum_i|c_i|^2=1.
\end{equation}
The coefficient vector in the zero-sum space is unique, up to an overall phase if the physical channel rather than the isometry is specified.

For $t,s>0$ write the orthogonal decomposition of $c$ into deviations within $B$, deviations within $S$, and one contrast:
\begin{align}
 u&=(c_i-\bar c_B)_{i\in B}, &v&=(c_i-\bar c_S)_{i\in S},
 &\beta&=\sqrt{\frac{n}{ts}}\sum_{i\in B}c_i .\label{eq:parts}
\end{align}
Here the bars on $c_B,c_S$ denote means, not complex conjugation. The unit contrast vector has value $\sqrt{s/(nt)}$ on $B$ and $-\sqrt{t/(ns)}$ on $S$. Hence $\|u\|^2+\|v\|^2+|\beta|^2=1$.

\begin{theorem}[Location-by-location probability]\label{th:first}
For $1\le t<d$ the exact probability at $B$ is
\begin{equation}\label{eq:first}
 \pf(V(c),B)=
 \begin{cases}
 0,& u\ne0,\\[2pt]
 \displaystyle\min\left\{\frac{ds}{t}|\beta|^2,\
                 \frac{ds}{ds-t}\|v\|^2\right\},&u=0 .
 \end{cases}
\end{equation}
For $t=d$ it is one if $u=0$ and zero otherwise. It is one for $t=0$ and zero for $t=n$.
\end{theorem}
\begin{proof}
Averaging a feasible $T$ over $\SU(d)$ preserves feasibility and trace, since $G_B$ commutes with the joint action and the logical factor in \eqref{eq:sdp} is identity. The resulting $T$ is identity on each magnetic factor tensored with a positive operator on its erased multiplicity. For $m=1$, any erased shape $\mu$ other than $\mu_0=(1^t)$ has $\mu_1>1$. The top-row addition in \eqref{eq:pieri} then has negative last coordinate. Its block has zero rows and forces the filter on $\mu$ to vanish. Thus an optimizer may be chosen of the form $\tau P_{\wedge^t}$ with $\tau\ge0$ and trace $D\tau$, where $D=\binom dt$. This restriction on $T$ does not permit dropping the columns of the other erased shapes from $G_B$.

First suppose $s>1$. There are two survivor irreps adjacent to $\mu_0$, the exterior $\nu_0=(1^s)$ and the hook $\nu_1=(2,1^{s-2})$. They have magnetic dimensions
\[
 D_0=\binom ds=\binom d{t-1},\qquad D_1=dD-D_0
\]
by the decomposition of $L\otimes\bigwedge^t\bar H$. The exterior survivor has one multiplicity row. If $t>1$, this row also receives the $t-1$ columns of the erased hook $(2,1^{t-2})$. The survivor hook has $s-1$ rows and receives only the exterior erased column. These multiplicities can be seen directly from the permutation action on \eqref{eq:c}. Restricted to permutations within $B$ and $S$, the zero-sum representation, after removing the common sign, is
\[
 (\mathrm{Std}_t\otimes\boldsymbol1)\ \oplus (\boldsymbol1\otimes\boldsymbol1)\ \oplus (\boldsymbol1\otimes\mathrm{Std}_s).
\]
Each nonzero summand occurs once, and the three carry inequivalent representations of the product of the two permutation groups. They are $u,\beta,v$ in \eqref{eq:parts}. Restoring the sign on both sets turns the trivial representations into exterior Specht modules and the standard representations into hook Specht modules. A standard space at size one is zero. Thus in the orthonormal matrix coordinates of Lemma~\ref{lm:block}, the exterior survivor row is $(u,\beta)$ and the hook survivor column is $v$, up to unitary bases and phases in the three summands. Their norms agree with \eqref{eq:parts}, since both coordinate systems use the same scaled Hilbert--Schmidt inner product. In particular no unspecified Clebsch--Gordan factor may be placed between $u$ and $\beta$.

By \eqref{eq:block} the exterior survivor tests the inequality
\begin{equation}\label{eq:bad}
 \begin{pmatrix}0&0\\0&\tau\end{pmatrix}
 \ \preceq\ \frac d{D_0}
 \begin{pmatrix}u^\dagger u&u^\dagger\beta\\
                 \overline\beta\,u&|\beta|^2\end{pmatrix}.
\end{equation}
If the row $u$ is nonzero, some vector $(b,1)$ satisfies $ub=-\beta$. It lies in the kernel on the right, whereas the quadratic form on the left is $\tau$. Therefore $\tau=0$. If $u=0$, the shared row has no off-diagonal term, and the two survivor constraints are simply $\tau\le d|\beta|^2/D_0$ and $\tau\le d\|v\|^2/D_1$. All other blocks compare zero to a positive operator. The objective $D\tau$ now gives \eqref{eq:first} because $D_0/D=t/s$.

If $s=1$, only the exterior survivor row remains. The erased exterior representation is one dimensional, and \eqref{eq:bad} still applies. A positive feasible $\tau$ requires $u=0$, $v=0$, $|\beta|=1$, and $D_0=d$. All coefficients on $B$ are then equal, and the zero-sum condition fixes the remaining coefficient. Using $\sum_iJ_i=0$ identifies the encoder, up to a phase, as $J_j$ for the surviving site $j$. Finally the intact code is inverted on its image for $t=0$, and with no survivor a map depending only on the trace of the input cannot produce $p\,\id$ with $p>0$.
\end{proof}

Two equal coefficients on an erased pair eliminate the first obstruction. They do not suffice for success if the contrast or the remaining deviations vanish in \eqref{eq:first}. A particularly sharp instance of the distinction is a routing encoder $J_j$ with $j\notin B$ and $|B|=2$. It has probability one. Arbitrarily small equivariant perturbations of \eqref{eq:c} that make the two erased coefficients distinct have probability zero.

\begin{corollary}\label{co:zero}
At $n=d+1$ the optimal worst-site single-erasure success is $d/(d+1)$. Every encoder has a pair with zero success, and therefore has a zero-success set at each larger erased size.
\end{corollary}
\begin{proof}
For $B=\{i\}$ put $x_i=|c_i|^2$. Then \eqref{eq:first} reduces to
\[
 p_i=\min\left\{d(d+1)x_i,\,
 \frac{d^2}{d^2-1}\left(1-\frac{d+1}{d}x_i\right)\right\}.
\]
Some $x_i\ge1/(d+1)$, so the decreasing term gives $p_i\le d/(d+1)$ at that site. Take $c_i=e^{2\pi\mathrm i(i-1)/n}/\sqrt n$. The zero-sum condition holds and the same bound is attained everywhere. For pair erasures positive success requires equality of the two coefficients, including for $d=2$ by the $s=1$ clause. Requiring this on every pair makes $c$ constant, contradicting \eqref{eq:c}. For any superset of a bad pair a putative recovery could be used for that pair by discarding the extra carriers.
\end{proof}

\section{The second admissible length}\label{sec:threshold}
We first establish a stronger rank conclusion for pairs than positive success requires. We then keep only a one-dimensional erased-system filter to handle larger sets.

\begin{proposition}\label{pr:full}
At $n=2d+1$ the Gram operator of a Haar multiplicity encoder is positive definite after every two-site erasure, almost surely.
\end{proposition}
\begin{proof}
Here $m=2$ and the two erased shapes $(2)$ and $(1,1)$ both have multiplicity one. Adding one box as in \eqref{eq:pieri}, their only shared survivor is $\nu_c=(2^{d-1},1)$, with two incoming columns. For $(2)$ the reversed complement is $(2^{d-1},0)$ and for $(1,1)$ it is $(2^{d-2},1,1)$. All other branches have a single column and are actual partitions, hence have at least one row. For $d=2$ the second complement has no initial twos and only its top row is addable. Transposing $\nu_c$ gives $(d,d-1)$. The two-row hook formula yields
\[
 r_{\nu_c}=\binom{2d-1}{d-1}-\binom{2d-1}{d-2}
           =\frac1{d+1}\binom{2d}{d}\ \ge 2.
\]
All rectangular matrices in \eqref{eq:block} therefore have at least as many rows as columns. Each is almost surely injective. Finitely many blocks and locations give the assertion. For instance, $T=\lambda_{\min}(G_B) I_E$ is a positive feasible filter.
\end{proof}

The proposition supplies a single encoder for all pairs, with a decoder allowed to depend on the pair. It and Corollary~\ref{co:zero} prove the minimum length statement. For any higher allowed length, append blocks of $d$ carriers in $\varepsilon$. This preserves covariance. Irrespective of where a pair is lost, discard the surviving ancillas, and if necessary discard extra base carriers until the known erased base set has size two. The decoder of the base code has positive success on every such set.

\begin{theorem}[The erased determinant filter]\label{th:beta}
Set $(n,t)=(2d+1,d)$. For a Haar-random encoder, let $\ps(V,B)$ be the optimum in \eqref{eq:sdp} restricted to $T=\tau P_{\wedge^d}$, where $P_{\wedge^d}$ projects onto the unique erased determinant line in $E$. For a fixed $B$,
\[
 \ps(V,B)\sim\mathrm{Beta}(1,K-1),\qquad K=f^{(3,2^{d-1})}.
\]
Almost surely the restricted success is positive simultaneously at all $N_B$ locations. For each $0\le x\le1$,
\begin{equation}\label{eq:ub}
 \Pr\{\min_{|B|=d}\ps(V,B)\ge x\}\ \ge\ 1-N_B(K-1)x .
\end{equation}
\end{theorem}
\begin{proof}
The erased singlet has just one survivor neighbor, the fundamental at degree $s=d+1$, labeled $\nu=(2,1^{d-1})$. Its magnetic dimension and survivor multiplicity are both $d$. A shape feeding this block must occur in the erased side of $L\otimes\overline{U_\mu}\supset U_\nu$. By duality and $H\otimes\bar H=\boldsymbol1\oplus\mathrm{Ad}$ only the singlet and the adjoint occur. At degree $d$ these are respectively $(1^d)$ and $(2,1^{d-2},0)$, with multiplicities $1,d-1$. Thus the relevant matrix $X$ has $d$ rows and $d$ columns. Write $X=(x_0,X_-)$ with first column belonging to the singlet. The magnetic prefactor $d/D_\nu$ in \eqref{eq:block} equals one. The only nonzero constraint on the filter is
\[
 \tau e_0e_0^\dagger\preceq X^\dagger X/\|z\|^2 ,
\]
where $e_0$ selects that first column. Almost surely $X$ is invertible. Conjugation by $(X^\dagger X)^{-1/2}$ gives the maximum as
\begin{equation}\label{eq:schur}
 \ps(V,B)=\bigl(\|z\|^2\, e_0^\dagger(X^\dagger X)^{-1}e_0\bigr)^{-1}
    =\frac{\|P_{(\ran X_-)^\perp}x_0\|^2}{\|z\|^2}.
\end{equation}
The last equality is the Schur complement of $X_-^\dagger X_-$. This projection is essential: using $\|x_0\|^2$ would ignore its overlap with the adjoint columns. Nor does this filter require measuring the lost carriers. The erased-system $T$ is a certificate for the survivor operation given in Lemma~\ref{lm:gram}.

Conditional on $X_-$, choose an orthonormal basis with the first vector orthogonal to its columns. The coordinates of $x_0$ in this basis are independent standard complex normals, and their joint law is independent of $X_-$. The squared norm of its first coordinate is $Y\sim\mathrm{Gamma}(1,1)$. The other $d-1$ coordinates have total squared norm $\mathrm{Gamma}(d-1,1)$ independent of $Y$ and of $X_-$. All $K-d$ entries of $z$ outside $x_0$ are independent of these rotated coordinates: even conditional on all those entries, the conditional law of the rotated $x_0$ is standard complex Gaussian. Thus $\|z\|^2=Y+Z$ where $Z$ has the independent $\mathrm{Gamma}(K-1,1)$ law. The ratio in \eqref{eq:schur} is beta distributed. A beta variable with these parameters is positive almost surely. Intersecting the finitely many probability-one events gives positivity at all locations. Its lower tail at $x$ is $1-(1-x)^{K-1}\le(K-1)x$. The union bound proves \eqref{eq:ub}.
\end{proof}

Transposition sends the encoder shape to $(d,d,1)$. The hook formula gives $K=d(2d+1)\binom{2d}{d}/[(d+1)(d+2)]$. Taking $x=1/[2N_B(K-1)]$ finishes Theorem~\ref{th:main}. For $d=2,3,4$ the one-location means $1/K$ are $1/5,1/21,1/84$, whereas the simultaneous existence bounds are $1/80,1/1400,1/20916$. The latter do not approximate an optimized worst-location probability. They quantify a positive result when the surviving system has only one more carrier than the erased system.

Figure~\ref{fig:scales} separates the two probability scales at further finite dimensions.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/singlet-scales.pdf}
\caption{\textbf{One location versus all locations for the determinant filter.} At $n=2d+1$ and $t=d$, the circles give the exact Haar mean at one fixed location. Diamonds give $1/[2N_B(K-1)]$: with probability at least $1/2$ over the encoder draw, the restricted filter attains at least that value at every location. Vertical segments associate quantities for the same $d$; they are not error bars. Neither series is the optimum over encoders and decoders.}\label{fig:scales}
\end{figure}

\section{What averaging over locations retains}\label{sec:twirl}
The block counts have two uses. For one encoder their deficits enter the support calculation \eqref{eq:dim}. Averaging first yields a different, often much larger, answer.

\begin{proposition}[Finite permutation bound]\label{pr:twirl}
Let $n=dm+1$ and $0\le t\le n-1$. For each encoder the average over all $t$-site locations, hence its worst-location success, is bounded above by
\begin{equation}\label{eq:mean}
 P_{\mathrm{av}}=\sum_{\mu}D_\mu f^\mu
   \min_{\nu\in\Bc(\mu)}\frac{d f^\nu}{K D_\nu}
 =\frac{s}{n}\,\E\!\left[\frac{m+d}{m+d-\mu_d}\right].
\end{equation}
The expectation uses the shape $\mu$ of the first $t$ entries of a uniformly chosen standard tableau of the rectangle $R=(m^d)$.
\end{proposition}
\begin{proof}
Fix a location and permute the encoder uniformly. This samples the original erased sets uniformly, up to local changes of basis that preserve \eqref{eq:sdp}. The optimal objective in \eqref{eq:sdp} is concave as a function of $G$: an average of feasible matrices remains feasible for the average constraint. The permutation action on $F_\Lambda$ is irreducible. Thus the averaged multiplicity-state projector is $I_K/K$, and the expectation of each block in \eqref{eq:block} is $d r_\nu I/(D_\nu K)$. Here $r_\nu$ comes from summing the $r_\nu$ coordinate variances in each Gram diagonal. For the averaged constraint one can average $T$ as well over the group and the permutations of the erased sites. It becomes a scalar $\tau_\mu$ on each erased Schur--Weyl space, bounded by the least eigenvalue of the incident blocks, with no further constraints. This proves the first expression.

If $\mu_1>m$, the top-row addition is absent from the survivor and the minimum is zero. Otherwise $a=a(\mu)$ is a partition of $s-1$. With $b_i=a_i+d-i$, the hook and Weyl dimension formulas give
\[
 \frac{f^a}{D_a}=\frac{(s-1)!\prod_{i<j}(j-i)}{\prod_i b_i!},
 \qquad
 \frac{f^{a+e_j}}{D_{a+e_j}}=\frac{s}{b_j+1}\frac{f^a}{D_a}.
\]
The least ratio is attained at $j=1$ and $b_1+1=m+d-\mu_d$. We have $D_a=D_\mu$ by duality, and the same quotient formula at $R$ gives $K=dn f^R/(m+d)$. The resulting weight $f^\mu f^a/f^R$ is precisely the probability of $\mu$: the prefix has $f^\mu$ fillings, and rotating the complement in $R$ and reversing its entry order gives $f^a$ suffix fillings. This identifies the expectation. The rectangular tableau measure itself is standard~\cite{panova}.
\end{proof}

For $t<d$, $\mu_d=0$ and $P_{\mathrm{av}}=s/n$. At $n=d+1$ and $t<d$, a routing encoder reaches this average, since its acceptance is one if its chosen site survives and zero otherwise. In particular for $d\ge3$ and two erasures the averaged bound is exactly $(d-1)/(d+1)$, although the optimized worst-pair success is zero. For $d=10$ these values are $9/11$ and zero. Taking a larger $d$ here changes the representation and keeps $m=1$ fixed.

\paragraph{A diagonal-symmetry control.}
To distinguish the location gap from the cost of a noncommuting symmetry, require only the diagonal maximal torus to act equivariantly. Logical basis state $a$ then has physical composition $m\boldsymbol1+e_a$. Let $X$ be the color counts in a uniform sample of $t$ objects drawn without replacement from $dm$ objects, $m$ of each color. Its law $H(x)$ is $\prod_i\binom m{x_i}/\binom{dm}t$. The corresponding average-location upper bound is
\begin{equation}\label{eq:tor}
 P_T=\frac{s}{n}\,\E\frac{m+1}{m+1-\min_i X_i}.
\end{equation}
Indeed, the common $T$ in \eqref{eq:sdp}, compressed to each logical basis vector, is bounded by its erased-state Gram matrix. If $P_x$ projects onto the strings with erased count $x$, the masses $\tr(P_xT)$ sum to $\tr T$ and are bounded by the outcome probabilities for every logical basis state. Its average over locations is bounded pointwise by every logical count distribution $H_a(x)$. The latter is hypergeometric in composition $m\boldsymbol1+e_a$, irrespective of the amplitudes within that sector: for each string the subset counts are the same, and the measurement is diagonal. When every $x_i\le m$, its ratio to $H(x)$ equals $s(m+1)/[n(m+1-x_a)]$. Otherwise at least one logical distribution assigns zero mass. Summing $\min_a H_a(x)$ proves \eqref{eq:tor}. This is again a converse, not a general finite construction.

For $t<d$ the two bounds agree. At $t=d$ the only way $\mu_d$ or $\min_i X_i$ can be positive is for the prefix to be $(1^d)$ or for the sample to contain every color. Their probabilities are respectively $m(m+1)\cdots(m+d-1)/(dm)_{\underline d}$ and $d!m^d/(dm)_{\underline d}$, where $(b)_{\underline d}=b(b-1)\cdots(b-d+1)$. The second follows by sampling ordered colors. For the first, the prefix has a unique filling and its suffix is the rotated rectangle $((m-1)^d)$, so one takes the ratio of the hook formulas for the two rectangles. Substitution yields
\[
 P_T-P_{\mathrm{av}}=\frac{n-d}{n}\,
 \frac{d!m^{d-1}-\prod_{i=0}^{d-2}(m+i)}{(dm)_{\underline d}}>0,
\]
where the product in the numerator is at most $(d-1)!m^{d-1}$. This separates two \emph{bounds}, not two achieved finite optimal probabilities.

For qubits one can exhibit an actual separation at $n=7,t=2$. Label the sites by the nonzero vectors of $\mathbb F_2^3$ and use the seven lines $\{a,b,a+b\}$. Encode the two computational states by equal positive superpositions of the seven incidence strings of these lines and of their seven complements, respectively. The weights are $3$ and $4$, so this is a centered diagonal-covariant encoding. Two distinct lines meet once, giving distance four within each class. A line and the complement of a different line have distance three, while a line and its own complement have distance seven. After at most two erasures, different original strings therefore still have different survivor strings. The columns of $M_B$ have disjoint supports and $G_B$ is diagonal. Pinching $T$ to the erased-string basis therefore preserves feasibility and trace. For any pair, the counts of $00,01,10,11$ in the first class are $(2,2,2,1)$, since each point lies on three lines and the pair lies on one. Complementing reverses these counts. Equation~\eqref{eq:sdp} gives $\sum_e\min(P_0(e),P_1(e))=6/7$. In contrast \eqref{eq:mean} at $(d,m,t)=(2,3,2)$ gives $11/14$. Thus the explicit diagonal code exceeds the bound for any fully covariant code on the same carriers. Here $11/14$ bounds the location average and thus the worst pair of every fully covariant encoder; it need not bound its best pair. No such separation of code optima is inferred just by comparing \eqref{eq:mean} and \eqref{eq:tor} elsewhere.

\section{Bounds of the result and numerical checks}
The pair threshold requires the same irreducible fundamental action on every carrier and on the single logical qudit. Enlarging the local representation, allowing a mixed encoder with an accessible label, or permitting error on the accepted branch is outside the theorem. The random-support formula answers a generic feasibility question. A zero generic dimension need not rule out a selected exceptional encoder. The first-sector proof is what excludes \emph{every} encoder for the worst-pair task. The beta law, conversely, describes a restricted filter for a fixed location, not its optimum over arbitrary decoders and not the law of a minimum over locations. No efficient decoding algorithm or robust success guarantee under additional noise follows.

We checked the first-sector formula by building determinant tensors in the physical product basis for $d=2,3,4,5$, reshaping the encoding isometry and testing the inclusion $L\otimes\bigwedge^t\bar H\subseteq\ran M_B^\dagger$. When this inclusion holds, let $Q$ be an isometric inclusion of that subspace. The largest scalar $\tau$ satisfies $\tau^{-1}=\lambda_{\max}(Q^\dagger G_B^+Q)$, by conjugating the filter inequality on the positive support. The 319 comparisons include routing, equal-coefficient, cyclic and random profiles. For 89 positive cases the contraction $\sqrt\tau\,Q^\dagger M_B^+$ was explicitly composed with $M_B$. No discrepancy in the probabilities exceeded $4\times 10^{-15}$ in this calculation. Coefficient equality and rank in floating point use tolerances. Neither can establish the zero in Theorem~\ref{th:first}.

The general support test used 480 hook-dimension parameter cases, 750 projected Gaussian sector comparisons and 34 direct product-space comparisons built from highest-weight kernels and collective lowering. Product-space checks also covered all 31 pairs for $(d,n)=(2,5),(3,7)$ and all 45 singlet-filter locations at $(d,t)=(2,2),(3,3)$ at those lengths. For the seven-qutrit pair test, the chosen scalar filter is $T_B=\tfrac12\lambda_{\min}(G_B)I_E$. Since $\dim E=d^2$, its smallest success over the 21 pairs is $\min_{|B|=2}d^2\lambda_{\min}(G_B)/2$. This was $0.0640$ in the original run and $0.1050$ on replay. The encoder coefficients are drawn in a numerically computed null-space basis, which need not agree across implementations. Both runs exhibit positive success, not the same physical encoder or an optimized probability. The simultaneous results for arbitrary $d$ use the dimension inequalities and Gaussian law, not sampling or numerical ranks.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis, critique, and figures. Astra 6.2 assisted with manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}